\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={A two-parameter Rosenthal bound for Schatten moments}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\Ph}{\Phi_p}
\title{A two-parameter Rosenthal bound for Schatten moments}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $Z=\sum_i Z_i$ be a sum of independent centered random matrices
or a sum over a uniform sample without replacement, with independent
random signs and unselected terms set to zero. For $p\ge2$, suppose that $s>0$ bounds the Schatten
$p$-norms of both $(\sum_i\E Z_i^*Z_i)^{1/2}$ and
$(\sum_i\E Z_i Z_i^*)^{1/2}$, and that $\sum_i\E\norm{Z_i}_p^p\le b^p$
with $b>0$. We prove
\[
 (\E\norm Z_p^p)^{1/p}\le C\left(b+\sqrt p\,s+
 \frac{p b}{\log(e+p b^2/s^2)}\right)
\]
with an absolute constant $C$. For $p\ge4$ this has the correct order
for every pair $(s,b)$ in each model, already for scalars.
For independent sums with $s/b=\log p$, the bound saves a factor
of order $\log p$ over the estimates obtained from Junge and Zeng
and from Jiao, Os\k{e}kowski, Wu and Zuo as $p\to\infty$.
\end{abstract}

\section{Two matrix models}
For $p>2$, a single rare jump can have a large $p$th moment and arbitrarily
small variance. The sum of $n$ independent uniform signs scaled by
$1/\sqrt n$ has variance one, yet the sum of the individual $p$th
moments is $n^{1-p/2}\to0$. How large can the moment of a matrix
sum be when we bound both quantities?

For $p\ge2$ and $s,b>0$ put
\[
 \Ph(s,b)=b+\sqrt p\,s+\frac{p b}{\log(e+p b^2/s^2)} .
\]
Use ordinary trace and write $\norm{A}_p=(\Tr|A|^p)^{1/p}$ for the
Schatten norm, where $|A|=(A^*A)^{1/2}$. All matrices in a sum
have the same finite dimensions. They can be real or complex and
need not be square. Constants implicit in $\lesssim$ are absolute.

\begin{theorem}\label{main}
Let $M=(\E\norm{Z}_p^p)^{1/p}$. In either of the following models
$M\lesssim\Ph(s,b)$ whenever $\beta\le b$ and
$\max\{\norm{V_c}_{p/2},\norm{V_r}_{p/2}\}\le s^2$.
\begin{enumerate}
\item For independent centered random matrices $X_1,\ldots,X_n$
with finite $p$th moments, set
\[
 Z=\sum_i X_i,\quad
 \beta^p=\sum_i\E\norm{X_i}_p^p,\quad
 V_c=\sum_i\E X_i^*X_i,\quad V_r=\sum_i\E X_iX_i^* .
\]
\item For deterministic matrices $A_1,\ldots,A_n$, a uniform $k$-subset
$S$ of $[n]$ with $1\le k\le n$, and independent uniform signs
$\varepsilon_i$ independent of $S$, set $r=k/n$ and
\[
 Z=\sum_{i\in S}\varepsilon_i A_i,\quad
 \beta^p=r\sum_i\norm{A_i}_p^p,\quad
 V_c=r\sum_i A_i^*A_i,\quad V_r=r\sum_i A_iA_i^* .
\]
\end{enumerate}
For every $p\ge4$ and $s,b>0$, the supremum of $M$ over scalar
examples satisfying the two bounds is at least $c\Ph(s,b)$ in each
model, for an absolute $c>0$. Here $n$ and, in the second model,
$k$ may vary.
\end{theorem}

\paragraph{Comparison with earlier bounds.}
For scalar sums, Pinelis gave bounds with a free parameter
\cite[Theorem 4.1]{P94} and later obtained exact Poisson extremal
formulas \cite{Pinelis}. For independent matrices, two estimates
in our notation are
\[
 M\lesssim\sqrt p\,s+p b
 \qquad\text{and}\qquad
 M\lesssim\frac{p}{\log p}(s+b).
\]
The first follows from Junge and Zeng \cite[Theorem 0.4]{JZ} by
taking conditional expectation onto the constant matrices.
The second follows from Jiao, Os\k{e}kowski, Wu and Zuo
\cite[Theorem 1.1]{JOWZ} by revealing one matrix at a time.
When $s=b\log p$, the moment term $p b$ dominates in the first
bound and the variance term $(p/\log p)s=p b$ dominates in the
second as $p\to\infty$. In Theorem~\ref{main},
$\log(e+p/\log^2 p)\sim\log p$ and $\sqrt p\log p=o(p/\log p)$,
so the bound has order $p b/\log p$.

\paragraph{The Schatten $X_p$ inequality.}
In the second model put $R=\sum_i\varepsilon_i A_i$. Convexity gives
\[
 \norm{V_c}_{p/2}
 =r\norm{\E R^*R}_{p/2}\le r(\E\norm{R}_p^p)^{2/p}
\]
and the same bound for $V_r$. Unless all $A_i=0$, apply the theorem
with both $s$ and $b$ equal to $(\beta^p+r^{p/2}\E\norm R_p^p)^{1/p}$.
As $\sqrt p\lesssim p/\log p$, it follows that
\begin{equation}\label{xp}
 \E\norm Z_p^p\le
 \left(\frac{Cp}{\log p}\right)^p
 \left(r\sum_i\norm{A_i}_p^p+r^{p/2}\E\norm R_p^p\right).
\end{equation}
This is the estimate in \cite[Question 7.2]{NS}.
It also follows from the earlier theorem of Jiao and coauthors
\cite[Theorem 1.1]{JOWZ}, as we explain in Section~7.

\section{A weighted trace estimate}

Why does a square appear as a weight in the next lemma?
For $p\ge4$, consider a self-adjoint sum $H=Y+\varepsilon A$ with one sign
$\varepsilon$ left to average. Put $q=p-2$ and $f(x)=x|x|^q$.
In the expansion of $\tr f(H)H$, the term from $\varepsilon A$
averages to
\[
 \tfrac12\tr\big(f(Y+A)-f(Y-A)\big)A .
\]
The two arguments differ by $2A$. Taking a divided difference thus
supplies a second copy of $A$, leading to the weight $A^2$ in
$\tr|H|^q A^2$ (Section~3).

To sum these weights into a variance bound we want to replace $H$
by $Y$, which omits the very summand whose square is the weight.
For scalars, the triangle inequality gives
\[
 |Y+\varepsilon A|\,|A|^{2/q}
 \le |Y|\,|A|^{2/q}+|A|^{p/q}.
\]
The lemma gives the same estimate after taking the $q$th root of
the weighted trace, even when $Y$ and $A$ do not commute.
The coefficient one on the first term matters because in Section~4
we raise the resulting bound to the power $q$.

Here $\tr$ is a fixed positive multiple of ordinary trace.
We prove the lemma for ordinary trace and then use homogeneity.

\begin{lemma}\label{weight}
For $q\ge2$ and self-adjoint $Y,A$, the function
\[
 t\longmapsto \left(\tr |Y+tA|^q A^2\right)^{1/q}
\]
is Lipschitz with constant $(\tr|A|^{q+2})^{1/q}$.
\end{lemma}
\begin{proof}
Write $X_t=Y+tA$, $F(t)=\tr |X_t|^q A^2$ and
$D=(\tr |A|^{q+2})^{1/q}$. Let $u_i,v_j$ be orthonormal eigenbases
of $X_t,X_z$ respectively with eigenvalues $x_i,y_j$.
For $g(x)=|x|^q$, put $g^{[1]}(x,y)=(g(x)-g(y))/(x-y)$
when $x\ne y$ and $g^{[1]}(x,x)=g'(x)$. Then
\[
 |g^{[1]}(x,y)|\le\tfrac q2(|x|^{q-1}+|y|^{q-1}).
\]
Indeed, integrate the derivative along the segment and use convexity
of $|\cdot|^{q-1}$. Since
$(x_i-y_j)u_i^*v_j=(t-z)u_i^*A v_j$, inserting the two bases gives
\[
 F(t)-F(z)=(t-z)\sum_{i,j}g^{[1]}(x_i,y_j)
 (u_i^* A v_j)(v_j^* A^2u_i).
\]
Put $a_i=u_i^*A^2u_i$ and $c_i=u_i^*A^4u_i$.
For fixed $i$, the sum over $j$ of the absolute products of the
two matrix entries is at most $\sqrt{a_ic_i}$ by Cauchy--Schwarz.
For $a_i>0$ use the spectral measure of $A$ at $u_i$, reweighted
by $\lambda^2/a_i$, and apply Jensen to $w\mapsto w^{q/2}$ at
$w=\lambda^2$. This gives
\[
 a_i(c_i/a_i)^{q/2}\le u_i^*|A|^{q+2}u_i.
\]
Rows with $a_i=0$ contribute zero. H\"older therefore gives
\[
 \sum_i|x_i|^{q-1}\sqrt{a_i c_i}
 \le F(t)^{1-1/q}\left(\sum_{i:a_i>0}a_i(c_i/a_i)^{q/2}\right)^{1/q}
 \le F(t)^{1-1/q}D .
\]
The corresponding column estimate uses $F(z)$. Thus
\[
 |F(t)-F(z)|\le \tfrac q2 |t-z|D
   \big(F(t)^{1-1/q}+F(z)^{1-1/q}\big).
\]
On every compact interval $F$ is bounded by
$\sup_t\norm{X_t}_\infty^q\,\tr A^2$ with the supremum taken there
and $\norm{\cdot}_\infty$ the operator norm.
Consequently $F$ is locally Lipschitz, and almost everywhere
$|F'|\le q D F^{1-1/q}$. For $\eta>0$ the absolutely continuous
function $(F+\eta)^{1/q}$ on that interval has derivative bounded
in absolute value by $D$ almost everywhere. Integrate and let
$\eta\downarrow0$.
\end{proof}

\section{Removing a summand}
Replace every matrix $A$ by the self-adjoint dilation
$\left(\begin{smallmatrix}0&A\\A^*&0\end{smallmatrix}\right)$
and use $\tr=\Tr/2$. Its $p$th absolute trace moment is $\Tr|A|^p$.
The variance matrix $V$ after dilation is block diagonal with blocks
$V_r,V_c$, so $(\tr V^{p/2})^{2/p}\le s^2$. From now on all matrices
are understood in this dilation. We can suppose $p>2$, since for
$p=2$ expansion of the square gives $M^2=\tr V\le s^2$.
Put $q=p-2$.

We shall use sums $H=\sum_i\varepsilon_i C_i$, with self-adjoint
$C_i$ independent of the signs as a family. Write
$H_i=H-\varepsilon_i C_i$, $D_i=C_i^2$, $T=\sum_i D_i$ and
$m=(\E\tr|H|^p)^{1/p}$.
We have
\begin{equation}\label{sign}
 m^p\le 2(p-1)\E\tr|H|^q T.
\end{equation}
Indeed, expand one factor $H$ in $\tr f(H)H$, where $f(x)=x|x|^q$.
For fixed coefficients and all signs except $\varepsilon_i$ the
$i$th term averages to
\[
 \tfrac12\tr\big(f(H_i+C_i)-f(H_i-C_i)\big)C_i .
\]
As in Lemma~\ref{weight}, insert eigenbases of $H_i+C_i,H_i-C_i$.
With ordinary trace the result is
$\sum_{a,b} f^{[1]}(x_a,y_b)|u_a^* C_i v_b|^2$.
Since $f'(x)=(p-1)|x|^q$, the divided difference is at most
$(p-1)(|x_a|^q+|y_b|^q)$. Summing proves \eqref{sign} with either
trace convention.

For fixed-size sampling take $C_i=\mathbf 1_{\{i\in S\}} A_i$, so
$m=M$. If $k>n/2$, $T\le 2V$ and H\"older in \eqref{sign} gives
$m^p\le 4(p-1)m^q s^2$, which suffices. Suppose henceforth that
$k\le n/2$ in this model.

For the independent model let $Y_i=X_i-X_i'$ with $X_i'$ independent
copies, and take $C_i=\delta_i Y_i$ where the selectors are independent
fair Bernoulli variables independent of all other inputs.
Centering and Jensen give
$M\le(\E\tr|\sum_i Y_i|^p)^{1/p}\le 2m$.
The second inequality follows by symmetry of the $Y_i$ and averaging
over the selectors inside the sum.

After removing $C_i$, the law of the remaining sum can depend
on $i$. To add up the weights $D_i$ we compare these laws with
a single distribution, that of $(H^\circ,T^\circ)$ below.
Both models satisfy
\begin{equation}\label{remove}
 \sum_i \E\tr|C_i|^p\le(2b)^p,\qquad
 \sum_i \E\tr G(H_i,T-D_i)D_i\le
       2\E\tr G(H^\circ,T^\circ)V
\end{equation}
for every positive semidefinite matrix-valued measurable function
$G$. In the sampling model $(H^\circ,T^\circ)$ comes from the same
procedure with $k-1$ selected indices. In the independent model
$(H^\circ,T^\circ)=(H,T)$.
The first estimate follows from the definitions and the triangle
inequality. For the second, in the sampling model the left side is
\[
 \frac{k}{n-k+1}\E\tr G(H^\circ,T^\circ)
             \sum_{i\notin S^\circ} A_i^2 ,
\]
where $S^\circ$ is the $(k-1)$-subset. This follows by counting each
pair of a selected set and a distinguished index in it. Enlarge the
sum to all indices and use $k/(n-k+1)\le 2r$. In the independent
model, $D_i$ is independent of $(H_i,T-D_i)$ and
$\E D_i=\E X_i^2$ by centering.
The law of $(H_i,T-D_i)$ is that of $(H,T)$ given $\delta_i=0$.
The corresponding conditional expectation of the nonnegative trace
against $\E X_i^2$ is bounded by twice its unconditional expectation.
Summing gives \eqref{remove}.

In both models
\[
 \E\tr|H^\circ|^p\le m^p,\qquad
 \E\tr(T^\circ)^{p/2}\le\E\tr T^{p/2}.
\]
For sampling, add one random missing term with a fresh sign and use
convexity for the first estimate and eigenvalue monotonicity for the
second.

\section{The upper bound for \texorpdfstring{$p\ge4$}{p >= 4}}
Apply Lemma~\ref{weight} in direction $C_i$ from $H_i$ to $H$.
Restoring the summand adds at most
$(\tr|C_i|^p)^{1/q}$ since $q+2=p$.
Minkowski over the indices and the probability space gives
\[
 \big(\E\tr|H|^q T\big)^{1/q}
 \le \left(\sum_i \E\tr|H_i|^q D_i\right)^{1/q}
     +\left(\sum_i\E\tr|C_i|^p\right)^{1/q}.
\]
The first sum is at most $2\E\tr|H^\circ|^q V\le 2m^q s^2$
by \eqref{remove} and H\"older for the trace and the expectation.
Thus \eqref{sign} implies
\[
 m^p\le 2p\left((2s^2)^{1/q}m+(2b)^{p/q}\right)^q.
\]
With $B=2b$, $t=m/B$ and $a=(2s^2/B^2)^{1/q}$ this reads,
for $t>0$,
\begin{equation}\label{scalar}
 t^2\le 2p(a+1/t)^q.
\end{equation}
If $a\le1/2$, then $t\ge4$ implies
$t^2\le 2p(3/4)^{p-2}$, giving $t\lesssim1$ in this case.
Otherwise
\[
 t^2\le 4p(s/B)^2 \exp(2p/t).
\]
Put $u=p B^2/s^2$ and $L=\log(e+u)$.
If $t\le 4p/L$ we are done. Otherwise
$t\le 2\sqrt p(s/B)(e+u)^{1/4}$.
For $u\le1$ this suffices, and for $u>1$ the last bound
is $\lesssim p u^{-1/4}\lesssim p/L$.
Since $B=2b$, this proves $M\lesssim\Ph(s,b)$.

\section{The remaining exponents}
For $2<p<4$ we have $q<2$, so the convexity argument in
Lemma~\ref{weight} no longer applies. We remove a summand from
$T$ instead. Put $h=p/2$ and $\alpha=h-1\in(0,1)$.
We use the elementary estimate for $U,D\ge0$ and $W=U+D$
\begin{equation}\label{small}
 \tr D(W^\alpha-U^\alpha)\le\tr D^{1+\alpha}.
\end{equation}
Work on the range of $W$, since both $U,D$ vanish on its kernel.
In eigenbases $u_i,v_j$ of $W,U$ with eigenvalues $w_i,z_j$,
respectively, the left side with ordinary trace is
\[
 \sum_{i,j}(w_i-z_j)(w_i^\alpha-z_j^\alpha)|u_i^*v_j|^2
 \le \sum_{i,j}w_i^{\alpha-1}|u_i^*Dv_j|^2
 =\Tr W^{\alpha-1}D^2 .
\]
Here the secant slope is at most
$\max(w_i,z_j)^{\alpha-1}\le w_i^{\alpha-1}$, since
$y^\alpha\ge y$ on $[0,1]$.
If $v$ is a unit eigenvector of $D$ of eigenvalue $d>0$, then
$W\ge d vv^*$ implies $d\,v^*W^{-1}v\le1$ by conjugation by
$W^{-1/2}$. Jensen for $x^{1-\alpha}$ in the spectral measure of
$W^{-1}$ at $v$ yields $v^*W^{\alpha-1}v\le d^{\alpha-1}$.
Summing against $d^2$ proves \eqref{small}.

Set $v=(\E\tr T^h)^{1/h}$. Apply \eqref{small} with
$D=D_i$, $U=T-D_i$, and sum over $i$ to get
\[
 v^h\le\sum_i\E\tr D_i(T-D_i)^{h-1}+\sum_i\E\tr D_i^h
 \le 2v^{h-1}s^2+(2b)^p
\]
by \eqref{remove} and H\"older. If $v\ge 4s^2$ this gives
$v^h\le 2(2b)^p$, so in all cases $v\lesssim s^2+b^2$.
By \eqref{sign} and H\"older, $m^p\le2(p-1)m^q v$,
as required.

\section{Scalar examples for the two budgets}
Assume $p\ge4$. We may use different examples for the three
terms of $\Ph$, since their sum is at most three times their maximum.
To achieve $b$ in the sampling model, take $k=1$ and a single
nonzero coefficient $b n^{1/p}$. The variance is $b^2 n^{2/p-1}$
and can be made arbitrarily small. The resulting single symmetric
random variable also works in the independent model.
For $\sqrt p\,s$, take $n=k$ and all coefficients $s/\sqrt n$,
which gives both models by using independent signs.
Here $\beta=s n^{1/p-1/2}\le b$ for large $n$.
For $\ell=\lfloor p/2\rfloor$, the $2\ell$th moment is at least
\[
 (s^2/n)^\ell\binom{n}{\ell}(2\ell)!/2^\ell
\]
by counting terms in which each used index occurs twice.
Letting $n$ grow and taking the $2\ell$th root gives the assertion,
since $(2\ell)!/(2^\ell\ell!)\ge\ell!$.

For the last term let
\[
 \lambda=(s/b)^{2p/(p-2)},\qquad c_0=b\lambda^{-1/p},
 \qquad L_0=\log(e+p/\lambda^{1-2/p}).
\]
Thus $s=c_0\sqrt\lambda$. If $\lambda\ge p$, then
$p b/(\sqrt p\,s)=\sqrt p\,\lambda^{-1/2+1/p}\le p^{1/p}$
and the variance example suffices. Suppose $0<\lambda<p$.
We can realize a signed Poisson sum of rate $\lambda$ and jump
size $c_0$ as a limit in distribution in either model while
respecting the budgets.
In the independent model, take $N>\lambda$ independent signed
jumps, each active with probability $\lambda/N$.
For sampling take a population of size $N$ with
$h_N=\lfloor\sqrt{\lambda N}\rfloor$ nonzero coefficients all
equal to $c_0$, and sample $h_N$ entries. Then the mean number
selected among the nonzero entries is $h_N^2/N\le\lambda$,
so the budgets hold. The probability of selecting none is
\[
 \prod_{j=0}^{h_N-1}\left(1-\frac{h_N}{N-j}\right)
 \longrightarrow e^{-\lambda}
\]
by expanding the logarithm, since the sum of the squared fractions
vanishes. The ratio of the probability of selecting $j$ to that
of selecting $j-1$ is
$(h_N-j+1)^2/[j(N-2h_N+j)]\to\lambda/j$ for fixed $j\ge1$.
The binomial count in the independent case has the same limiting
probabilities. In particular the supremum of $M$ for either model
is at least
\[
 c_0 j \left(e^{-\lambda}\frac{(\lambda/2)^j}{j!}\right)^{1/p}
\]
by keeping only the event of exactly $j$ active terms, all positive.

Put $L=\log(e+p/\lambda)$. We have $L\le2L_0$, directly if
$\lambda\ge1$ and by $p/\lambda\le(p/\lambda^{1-2/p})^2$ otherwise.
If $p/L<2$, the example for $b$ suffices.
Else choose $j=\lfloor p/L\rfloor\ge p/(2L)$. Then
$j\log(2j/\lambda)\le(p/L)(L+\log 2)\le 2p$, and $j!\le j^j$.
The last display is at least $e^{-3}c_0 j$.
As $c_0\ge b p^{-1/p}$, this proves the lower bound for $p b/L_0$.

\section{Relation to the noncommutative Burkholder inequality}
For clarity we record why \eqref{xp} already follows from the theorem
of Jiao, Os\k{e}kowski, Wu and Zuo \cite[Theorem 1.1]{JOWZ}.
Work with the self-adjoint dilations and take a uniform permutation
$\pi$ independent of the signs. In the finite algebra of matrix-valued
random variables use expectation of normalized matrix trace.
Start with constant matrices and reveal $(\pi_j,\varepsilon_{\pi_j})$
one pair at a time. After a zero first increment, take the differences
$\varepsilon_{\pi_j}A_{\pi_j}$ for $j\le k$, then zeros.
For $k\le n/2$ both predictable square sums equal
\[
 \sum_{j=1}^k
 \frac{\sum_{i\notin\{\pi_1,\ldots,\pi_{j-1}\}} A_i^2}{n-j+1}
 \le 2V .
\]
The sum of the individual absolute trace moments is $\beta^p$
using our half-trace convention. The trace normalization cancels
between the two sides of the cited inequality, which therefore gives
$M\lesssim(p/\log p)(s+\beta)$ with $s^2=(\tr V^{p/2})^{2/p}$.
This gives \eqref{xp} by the variance comparison in Section~1.
For $k>n/2$, conditioning the full sum on the selected set and signs
gives the selected sum, so Jensen proves \eqref{xp} directly.
This deduction uses the stated result of \cite{JOWZ}. The proof of
Theorem~\ref{main} above is independent of it.

\section*{Scope of the formalization}
The Lean~4 theorem \texttt{Xp.weighted\_trace\_lipschitz} proves
Lemma~\ref{weight} for real symmetric matrices with ordinary trace,
all real $q\ge2$ and the constant one.
It uses a maximum argument for the scalar root estimate.
The complex case, the probabilistic estimates, the lower bounds
and the deduction of \eqref{xp} are outside this formalization.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs, wrote the manuscript
and the Lean code, and conducted internal reviews. There has been no independent human
verification.

\end{document}